\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundred and first paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\A}{\mathcal A}
\newcommand{\V}{\mathcal V}
\newcommand{\Scl}{\mathcal S}

\newcommand{\E}{\mathcal E}

\newcommand{\rankb}{\mathfrak h}

\newcommand{\ad}{\mathrm{ad}}
\newcommand{\fix}{\mathrm{fix}}

\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Top}{Top}
\DeclareMathOperator{\diag}{diag}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\title[CGI 101 --- Adaptive recovery of planar sums]{CGI 101 --- Summing \(p\) Planar Vectors with Two Corrupted Readings in \(3p+6\) Adaptive Queries}
\hypersetup{pdftitle={CGI 101 — Summing p Planar Vectors with Two Corrupted Readings in 3p + 6 Adaptive Queries}}
\begin{document}
\begin{abstract}
For the sum of \(p\ge2\) planar vectors, each ordinary reading
of a vector has a known positive error bound. If an adversary
can replace two entire readings without warning, the ordinary
minimax error requires exactly \(3p+6\) adaptive queries or
\(7p\) queries on a fixed schedule. The adaptive upper bound uses
an area comparison between two rows of observations. The lower
bound applies to all deterministic estimators. For one replacement
in Euclidean dimension \(D\), the adaptive cost is
\(2p+\sum_{q=1}^p\lfloor D/q\rfloor\).
We give an exact game for one replacement with unequal costs,
marked erasures and simultaneous matrix outputs. A dual
characterization transfers the query bounds to analytic
extrapolation. For an explicit error profile on \([2,2p]\), the
ordinary minimax error at \(2p+1\) is the reciprocal of the
central binomial coefficient \(\binom{2p}{p}\).
\end{abstract}
\maketitle

\section{Which observations must be repeated?}\label{sec:first}

Four instruments measure four fixed planar displacements. Each
ordinary reading lies within one millimetre of the true displacement.
Adding one reading from each instrument gives the total displacement
to within four millimetres. Repetition cannot improve this guarantee.
If every reading is zero, all four displacements could point one
millimetre to the left or all four to the right. The two totals
are eight millimetres apart.

Now allow two readings in the entire experiment to be replaced
by arbitrary vectors, with no warning and no marked erasures.
To retain the four-millimetre guarantee, a fixed schedule needs
seven readings per instrument, hence \textbf{28 queries}.
An adaptive strategy starts with three readings per instrument
and uses their geometry to allocate at most six more, for a total
of \textbf{18 queries}. This saves ten readings, or \(35.7\%\).
Even a nonlinear deterministic estimator cannot guarantee the
same accuracy in 17 queries (Theorems~\ref{main} and~\ref{thm:planar}).

Let \(u_1,\ldots,u_p\) be unknown vectors in a real normed space \(X\).
A query of row \(j\) ordinarily returns a vector \(Y\) with
\(\|Y-u_j\|\le d_j\), where \(d_j>0\) is known.
The ordinary errors may change at every query.
Our target is \(u_1+\cdots+u_p\). The smallest worst-case error
with unrestricted ordinary queries is
\[
                    E=d_1+\cdots+d_p .
\]
Adding one answer from each row attains it. All-zero answers are
consistent with \(u_j=d_j v\) for every unit vector \(v\).

Suppose that at most one answer can be replaced by an arbitrary vector.
For two rows of planar vectors, four queries of each row suffice.
With seven queries one can still guarantee the error \(E\).
Take two answers from each row and a third from either row.
Lift the five vectors by appending their row labels \((1,0)\) or \((0,1)\).
They lie in a three-dimensional affine space. A Radon partition gives
a point \((z,\alpha)\) with two convex representations on disjoint
index sets. After one replacement at least one representation uses
only ordinary answers. The row masses \(\alpha_1,\alpha_2\) are the
same for both representations. Multiply by \(1/\max_j\alpha_j\)
to complete one row. The other row already has at least two answers.
Bring its count to four and use another Radon partition for its
remaining mass. The choice of the last row depends on the answers.

This example raises two questions. Can a nonlinear estimator
improve on the convex combinations used above? How many of the
previous answers remain useful when several outputs are requested
from the same observations? We answer both questions by constructing
inputs that realize the adverse choices of a finite counting game.

\subsection{Model and statements}
Throughout, \(X\ne\{0\}\) is finite dimensional. We count complex
spaces in real dimensions. A query produces either a vector or an
erasure mark. Across the entire experiment at most \(e\) vectors may
be arbitrary replacements and at most \(s\) queries may return marks.
A replacement carries no mark. The true input is fixed. Every query
costs one unit unless other prices are specified. Algorithms are
deterministic, may stop early and have a finite uniform query bound.
They may use exact real arithmetic and arbitrary decision rules.
A fixed schedule specifies the complete list before observing any answers.
The quantities \(N_{\ad},N_{\fix}\) are the least worst-case costs
that guarantee error at most \(E\).

Consider the maximum norm on simultaneous outputs
\begin{equation}\label{product}
 X=\bigoplus_{b=1}^B X_b,\qquad
 \|(v_b)\|=\max_b\|v_b\|_b,\qquad D_b=\dim_{\R} X_b,\quad D_*=\max_b D_b.
\end{equation}
One answer reports all blocks. The replacement budget counts whole
answers. The results apply when each block is a smooth normed space
or a real or complex rectangular matrix space with the operator norm.
A more general condition appears in Section~\ref{sec:flags}.

For \(k\ge1\), let \(\Top_k\) denote the sum of the largest \(k\)
members of a multiset, with repetitions. Put
\[
 \mathcal L(t)=
 \left\{\!\left\{\fl{\frac{tD_b}{q}}:
               1\le b\le B,\ 1\le q\le p\right\}\!\right\}.
\]
\begin{thm}\label{main}
For the sum problem with \eqref{product},
\begin{align}
 N_{\fix}&=p\bigl(1+s+(D_*+1)e\bigr),\label{fixed}\\
 e\Top_p\mathcal L(1)
   &\le N_{\ad}-p(e+1)-s\le\Top_p\mathcal L(e).\label{general}
\end{align}
In particular, one replacement gives the exact value
\begin{equation}\label{one}
                 N_{\ad}=2p+s+\Top_p\mathcal L(1).
\end{equation}
For two replacements and \(D_*\le2\), the lower bound in
\eqref{general} is exact (Section~\ref{sec:plane}).
For the maximum norm on \(\R^B\) and all \(e\) the exact value is
\(p(e+1)+s+e\min(p,B)\).
\end{thm}

\smallskip\noindent
\textit{A divisor sum for one replacement.}
For one Euclidean block of dimension \(D\), \eqref{one} gives
\[
 N_{\ad}-2p-s=\sum_{q=1}^p\fl{D/q}
 =\sum_{m=1}^D\#\{q\in\mathbb Z:1\le q\le p,\ q\mid m\}.
\]
Both sums count positive integer pairs \((q,r)\) with \(q\le p\)
and \(qr\le D\), first by \(q\) and then by \(m=qr\).
For \(p\ge D\) this is the classical divisor summatory function
\(\sum_{m\le D}\tau(m)\), where \(\tau(m)\) counts positive divisors.
With \(h=\fl{\sqrt D}\), at least one coordinate is at most \(h\).
The overlap is the full \(h\)-by-\(h\) square, so
\[
 \sum_{m\le D}\tau(m)=2\sum_{q=1}^h\fl{D/q}-h^2
 =D\log D+(2\gamma-1)D+O(\sqrt D).
\]
Indeed, removing the floors costs \(O(h)\), and
\(\sum_{q\le h}1/q=\log h+\gamma+O(1/h)\) with Euler's constant
\(\gamma\). For \(p=D=10\) and \(s=0\), the cost is \(20+27=47\)
against \(120\) for a fixed schedule.

For four rows and simultaneous Euclidean outputs of dimensions
\(6,3,1\), the four largest entries for one replacement are
\(6,3,3,2\). The cost is \(22+s\), compared with \(32+4s\) for a
fixed schedule. The largest block alone would cost \(20+s\).
Treating the output as one Euclidean vector of dimension ten
would give \(28+s\). The grouping affects the answer.

Write \(n_j\) for the number of unmarked answers, including
replacements, and \(m_j\) for the total number of queries in row \(j\).
Brackets denote decreasing order statistics. For \(1\le q\le p\)
define
\begin{equation}\label{fill}
 K_q(s)=\max\left\{k\in\mathbb Z_{\ge0}:
 \min_{\substack{q_b\in\mathbb Z_{\ge0}\\\sum_b q_b=q}}
              \sum_b(kq_b-eD_b)_+\le s\right\},
 \qquad a_+=\max(a,0).
\end{equation}
\begin{thm}\label{order}
For each \(q\), the smallest worst-case \(m_{[q]}\) is
\(e+1+K_q(s)\). The smallest worst-case \(n_{[q]}\) is
\(e+1+K_q(0)\). One strategy attains all the bounds on \(m\)
simultaneously, and one attains all the bounds on \(n\)
simultaneously. For \(e=1\), a finite game decides feasibility of
every joint downward closed constraint on the row counts, including
valid and paid counts together and costs at unequal prices.
\end{thm}

The worst histories for different ranks can differ. With two real
scalars, two replacements and no marks, the individual maxima are
five and four under optimal rank bounds. The minimum worst-case
total is eight. Summing the two maxima gives nine.

Section~\ref{sec:dual} characterizes optimal recovery under
replacements by a game with unrestricted vector replies.
Sections~\ref{sec:count} and~\ref{sec:flags} replace the vectors by
integer counts. Sections~\ref{sec:cost}--\ref{sec:weighted}
prove the formulas and give a weighted example in which forgetting
the surviving counts changes the answer.
Section~\ref{sec:analytic} proves the same results for bounded analytic
functions, where a query may choose any point of a compact set.

\subsection{Related work}
Linear optimal recovery under ordinary uncertainty is classical.
Ettehad and Foucart~\cite[Theorem 4]{ef} give an optimization
description for scalar linear functionals with observation errors.
Foucart~\cite{fou} treats prediction of vector-valued functions at
fixed sites, with a maximum norm on the predicted values.
Osipenko~\cite{os} studies when adaptive and nonadaptive methods
have equal error under noisy information. Allowing a union over
unknown faulty subsets gives a nonconvex error model here. We fix
the error at its ordinary optimum and minimize the cost of attaining it.

The analytic problem in Section~\ref{sec:analytic} shares its
bounded function class with earlier work on integration along a
disk diameter~\cite{cgi58}. The strip and equispaced quadrature
problems in~\cite{cgi63,cgi64} concern the influence of bounded
noise on sampling and weights. Here arbitrary replacements change
which repetitions are necessary to preserve the ordinary optimum.
The geometric connection to~\cite{cgi76} lies in the intersection
of convex hulls after deletions. There the adversary removes whole
color classes. Here a deletion removes an indexed reading, and
every surviving representation must preserve the mass of each row.

In resilient consensus, Wang, Mou and Sundaram~\cite{wms} use
intersections of convex hulls to compute resilient convex combinations.
Abbas, Shabbir, Li and Koutsoukos~\cite{aslk} relate safe points
to centerpoints. We use the classical common-point argument on
labelled observations. The labels conserve the contribution of each
row, even when several partial estimates reuse the same data.
Sober\'on's equal-coefficient theorem~\cite[Theorem 1]{sob}
gives a related initialization. For \(eD+1\) rows of \(e+1\)
points it gives \(e+1\) disjoint representations with common row
masses, one point from each row per representation. Our procedure
must complete a prescribed mass in every row and decide which
rows receive the next observations. The converse must also treat
estimators with no prescribed form.
For a general norm the fixed-schedule parameter is the classical
Helly dimension characterized by B\'ar\'any and Kincses~\cite{bk}.

Optimal recovery in spaces of analytic functions has a substantial
literature. Osipenko and Stessin~\cite{oss} study inaccurate data in the
disk. Ng and Tsang~\cite{nt} analyze extremal Chebyshev--Blaschke
products. Our application uses a scalar alternation argument to
identify sites that remain necessary even if the algorithm can
move to nearby points during the experiment.

\section{A dual game for arbitrary output norms}\label{sec:dual}

Let \(K\) be a nonempty compact metric space and \(d\) a strictly
positive continuous function on \(K\). A scalar experiment consists
of a convex centrally symmetric set
\(\Scl\subset C(K,\R)\times\R\), symmetric about zero.
The unknown pair \((g,t)\) has signal \(g\) and target \(t\).
Suppose that
\begin{equation}\label{zero}
 E=\max\{t:(g,t)\in\Scl,\ |g|\le d\}\in(0,\infty)
\end{equation}
is attained by \((f,E)\). The vector experiment is a class
\(\V\subset C(K,X)\times X\) with the following two properties.
\begin{enumerate}
\item For every \((g,t)\in\Scl\) and every unit \(v\in X\),
      \((gv,tv)\in\V\).
\item For every \((G,T)\in\V\) and every unit \(\phi\in X^*\),
      \((\phi G,\phi T)\in\Scl\).
\end{enumerate}
Ordinary answers at \(x\) satisfy \(\|Y-G(x)\|\le d(x)\).
The objective is error at most \(E\) in \(T\). The pair
\(\pm(fv,Ev)\) makes this a lower bound even with full information
subject to ordinary errors. In the sum problem \(K=\{1,\ldots,p\}\),
\(g\) is unrestricted and \(t=\sum_jg(j)\).

For an indexed list \(I=(x_i)\), possibly with repetitions, set
\begin{equation}\label{coeff}
 \A(I)=\left\{a\in\R^I:
 \sup_{(g,t)\in\Scl}\left(t-\sum_{i\in I}a_i g(x_i)\right)
      +\sum_{i\in I}|a_i|d(x_i)\le E\right\}.
\end{equation}
This set is compact, possibly empty. Indeed, zero belongs to \(\Scl\),
so every such vector has \(\ell_1\) norm at most \(E/\min d\).
Its elements are precisely the coefficients of scalar linear
estimators with ordinary worst-case error at most \(E\).
Any such estimator works on \(\V\) by the projection property.
Evaluation at \((f,E)\) shows that \(a_i=0\) off the contact set
\[
               C=\{x:|f(x)|=d(x)\},
\]
and \(a_i=\sigma_i |a_i|\) on it, with
\(\sigma_i=\sgn f(x_i)\) at a contact.
For summation the coefficients on the copies of each row are
nonnegative and sum to one.

Let \(\E_X\) consist of the exposed points of the dual unit ball.
For each \(\phi\in\E_X\) there is a primal unit vector \(v\) with
\(\phi(v)=1\) such that no other unit functional takes value one there.
Thus the norm is differentiable at \(v\) with derivative \(\phi\).
We use the finite-dimensional facts that \(\E_X\) is symmetric and
norming. The latter follows from Straszewicz's theorem or by
approximating a vector by points of differentiability of the norm.

\subsection{Unrestricted replies}
In an auxiliary game a query returns an arbitrary \(V_i\in X\)
or a mark, with at most \(s\) marks. Let \(I\) now index all
unmarked replies. The player may finish successfully if there is a
\(z\in X\) satisfying
\begin{equation}\label{cuts}
 \phi(z)\ \ge\ b_{H,\phi}
   :=\min_{a\in\A(I\setminus H)}
         \sum_{i\in I\setminus H} a_i\phi(V_i)
 \quad (|H|\le e,\ \phi\in\E_X).
\end{equation}
An empty minimum is \(+\infty\). Tests may equivalently be written
with positive multiples of the functionals. In the Euclidean sum
problem the test for one \(H\) asks for membership in the sum of
the convex hulls of the remaining row answers. For a general norm
only the indicated support directions are needed.

\begin{thm}\label{duality}
For every finite horizon, preserving the error \(E\) is equivalent
to winning the unrestricted game \eqref{cuts} within that horizon.
If the game is lost, some \(\delta>0\) depending on the experiment
and the horizon forces worst-case error at least \(E+\delta\).
The same assertion for count-compliant algorithms holds with
additional downward closed count restrictions when the
queries are divided into finitely many relatively open and closed
classes, and the restrictions depend on the discrete query classes
and the marks.
\end{thm}

\begin{proof}
Apply a winning strategy to the actual answers. For the true faulty
set \(H\), every estimate on the right of \eqref{cuts} is within
\(E\) of the target. Hence \(\phi(T-z)\le E\) for all the norming
directions. This proves sufficiency.

For the converse fix a failed terminal test. A finite subsystem
already fails. Indeed, if all right sides are finite, include both
signs of a basis of exposed functionals to get a compact box or an
immediate contradiction. An infinite right side allows both signs
of one direction. We can choose finitely many tests, replace their
right sides by finite strictly smaller numbers \(b_l\), and still
have an inconsistent system. By the finite alternative for linear
inequalities there are \(\alpha_l\ge0\) such that
\begin{equation}\label{alt}
       \sum_l\alpha_l\phi_l=0,\qquad
       \sum_l\alpha_l b_l>0 .
\end{equation}
For finite right sides one may first obtain a strict positive sum
and then decrease the bounds slightly.

For a single chosen test write \(J=I\setminus H_l\),
\(\phi=\phi_l\), \(b=b_l\). There are \(\lambda\ge0\) and
\((g,t)\in\Scl\) with
\begin{equation}\label{strict}
 \lambda(t-E)>b,\qquad
 \sigma_i\lambda(g(x_i)-f(x_i))<\sigma_i\phi(V_i)
 \quad(i\in J,\ x_i\in C).
\end{equation}
To verify this, take the cone of the vectors
\[
 \lambda\left((\sigma_i(g(x_i)-f(x_i)))_{i\in J,\ x_i\in C},\ t-E\right).
\]
It is convex since \(\Scl\) is convex. If it misses the open
region prescribed by \eqref{strict}, separation gives nonnegative
multipliers \(w_i,r\), not all zero, with
\begin{align*}
  \sum_i w_i\sigma_i(g(x_i)-f(x_i))&\ge r(t-E)
                         &&((g,t)\in\Scl),\\
  \sum_i w_i\sigma_i\phi(V_i)&\le rb .
\end{align*}
The first inequality at zero forces \(r>0\), because all \(d(x_i)>0\).
Consequently \(a_i=w_i\sigma_i/r\), extended by zero off the contacts,
belongs to \(\A(J)\) and has cost at most \(b\) in \eqref{cuts}.
This contradicts the choice of \(b\).

Choose a unit \(v_l\) exposing \(\phi_l\). For \(0<\eps\) sufficiently
small, replace every unmarked reply by \(\eps V_i\). For test \(l\)
use the allowed vector input
\begin{equation}\label{world}
 \bigl((f+\eps\lambda(g-f))v_l,\ (E+\eps\lambda(t-E))v_l\bigr).
\end{equation}
Here the scalar pair and \(\lambda\) are those of \eqref{strict} for
this test, and \(\eps\lambda\le1\). At an undeleted contact the
right derivative at zero of the error norm is
\(\sigma_i(\lambda(g-f)(x_i)-\phi_l(V_i))<0\).
Every other undeleted point has strict slack at zero.
Thus all prescribed honest answers meet the noise bounds. For any
single output \(Z\), taking the weighted average of the lower bounds
\(\phi_l(T_l-Z)\) gives worst error greater than
\[
                  E+\eps\,\frac{\sum_l\alpha_l b_l}{\sum_l\alpha_l}.
\]
Each input needs only its own deleted set. All inputs reproduce
the same history, including the query choices.

It remains to make the scale independent of an adaptive algorithm.
First, the terminal certificate just obtained persists for points
near the specified \(x_i\), keeping the replies fixed.
For sufficiently small positive scale the honest inequalities
are strict. Fix one such scale \(\eps_0\). Continuity keeps them
strict in a neighborhood at \(\eps_0\). At scale zero they hold
everywhere, so convexity gives the same conclusion for every
\(0<\eps\le\eps_0\) in that neighborhood. The lower bound has a
fixed positive coefficient of \(\eps\).

Use backward induction on the remaining horizon. At a losing state,
stopping fails, and for each possible next site there is a reply
or permitted mark leading to a losing state. The induction hypothesis
gives a neighborhood of the old and new sites on which this same
reply and a continuation work. Extract finitely many product
neighborhoods covering the choices of the next site by compactness
of \(K\), and intersect their neighborhoods of the old sites.
Take the smallest scale and positive coefficient among the available
certificates, with arbitrary positive bounds if only count violations occur. The discrete classes may be held
fixed locally. A forbidden stop needs no error certificate, since
sufficiently small replies are consistent even with the zero input.
The construction uses only finitely many replies, so the scale can
also ensure this consistency at every prefix. A policy violating the count constraints on such a prefix is already
disqualified.
At the initial state this induction supplies a single scale and a
strict gap. No continuity of the algorithm has been used.
\end{proof}

\subsection{Fixed schedules}
Let \(\rankb(X)+1\) be the largest cardinality of a minimally
positively dependent family of exposed unit functionals.
Such a family has a relation with all coefficients positive and
each proper subfamily is independent. Indeed, a second independent
relation would let one decrease a positive coefficient to zero
while retaining a nonzero nonnegative relation. In particular
\(1\le\rankb(X)\le\dim X\). This is the Helly dimension of the
unit ball~\cite{bk}.

\begin{thm}\label{deletion}
A fixed indexed list \(I_0\) permits recovery within \(E\) if and only if
\[
       \A(I_0\setminus T)\ne\varnothing
    \quad\text{whenever}\quad |T|\le(\rankb(X)+1)e+s .
\]
\end{thm}
\begin{proof}
After the marks, inconsistency in \eqref{cuts} has a positive
certificate on at most \(\rankb(X)+1\) tests. To see this for
finite bounds, maximize the weighted right side among the
nonnegative relations on a finite inconsistent subsystem with
coefficients summing to one. An extreme maximizer has minimal
positive support. For an infinite bound use opposite tests.
The union of the corresponding deletion sets and the marks leaves
an estimator by hypothesis. Its value satisfies all chosen tests,
a contradiction.

Conversely, split a violating \(T\) into at most \(s\) marks and
disjoint sets \(H_l\) of size at most \(e\), indexed by a maximal
minimal positive family \(\phi_l\). The coefficient set on the
unmarked list with any \(H_l\) removed must be nonempty, or
\eqref{cuts} already fails. At each \(i\in H_l\) choose a vector
\(V_i\) with \(\phi_k(V_i)=\sigma_i\) for \(k\ne l\) if \(x_i\)
is a contact. The proper subfamily is independent. Give zero
elsewhere. For test \(k\), the right side is the minimum total
absolute coefficient on \(T\) still present. This minimum is
positive by compactness, since zero mass there would extend an
estimator on \(I_0\setminus T\). The positive relation rules out
a common answer. The terminal part of Theorem~\ref{duality} applies.
\end{proof}

\section{A finite counting game}\label{sec:count}

\subsection{Rows in a scalar experiment}
The following assumptions identify \(p\) rows in the general model.
Suppose there are disjoint compact query classes \(K_1,\ldots,K_p\),
open relative to \(K\), and a point \(x_j^*\in K_j\) in each, with
the following properties.
\begin{enumerate}
\item A coefficient vector \(\ell\) belongs to
      \(\A((x_1^*,\ldots,x_p^*))\).
\item For some \(\eta>0\), on every finite list \(I\) with
      \(a\in\A(I)\) one has
\begin{equation}\label{essential}
       \sum_{i:\ x_i\in K_j}|a_i|\ge\eta \qquad(1\le j\le p).
\end{equation}
\end{enumerate}
We call these the row assumptions. They imply \(\ell_j\ne0\).
For summation, take singleton classes and \(\eta=1\).
Queries outside the classes are allowed and charged. They can be
discarded when stating lower bounds on the counts within the classes.
The arguments also apply when the classes arise by cutting a compact
set in gaps between contact sets and assigning the cut points to
either side. In the converse use disjoint compact copies of the
closed pieces, allowing the algorithm to choose either copy of a
cut point. The copies have the same signals and noise bounds.

If \(e=0\), one unmarked query per row is sufficient and necessary,
and \(N_{\ad}=p+s\). We give the games for \(e\ge1\).
The common initial cost is \(e+1\) unmarked answers in each row.
The adversary may use any part of its \(s\) marks before these
initial answers, distributed arbitrarily across the rows. Write
\(l_j\) for the marks, \(n_j\) for the unmarked count and \(m_j=n_j+l_j\).

Each block \(b\) has a set \(A_b\) of active rows. The adversary
chooses the initial sets subject to
\begin{equation}\label{quota}
                      \sum_{j\in A_b} k(n_j)\le C_b .
\end{equation}
There are two choices of load \(k\) and capacity \(C_b\).
\begin{center}
\begin{tabular}{lcc}
\toprule
Game & Load of an active row & Capacity of block \(b\)\\
\midrule
Lower & \(\displaystyle k(n)=\ceil{(n-e)/e}\) & \(D_b\)\\[3pt]
Upper & \(\displaystyle k(n)=n-e\) & \(eD_b\)\\
\bottomrule
\end{tabular}
\end{center}
The player queries a row in the union of the active sets. Subject
to its remaining budget the adversary may give a mark, increasing
\(l_j\) alone. Otherwise \(n_j\) increases by one. In each block
where \eqref{quota} fails, the adversary removes one row of its
choice from \(A_b\). The excess is one, so any removal suffices.
The removed row can differ from the queried row. No row reenters
that block. The game ends when all the active sets are empty.
The game is finite since every row queried after initialization is active
in some block and its count while active is bounded by \eqref{quota}.

\begin{thm}\label{games}
Assume the row assumptions and \eqref{product}. Let a terminal
constraint on \((n_j,l_j)_{j=1}^p\) be closed under decreasing any
counts. A winning strategy in the upper game suffices for recovery
within \(E\) under that constraint. If each block has the property
in Section~\ref{sec:flags}, winning the lower game is necessary.
For one replacement the games coincide.
\end{thm}

\subsection{From a counting strategy to an estimator}
We prove the upper implication. Query only the \(x_j^*\).
In each block multiply the answers at row \(j\) by \(\ell_j\).
Call the resulting block vectors \(v_{ji}\), with \(i\) indexing
the unmarked answers at that row. Fix a block of dimension \(D\).
For each possible deletion of at most \(e\) answers, the aim is to
represent a common output as a sum of one convex combination per row
using only surviving vectors. Such an output works. For the true
deletion it is a convex combination of the estimates obtained by
selecting one ordinary observation per row. The product of the row
coefficients supplies the convex weights. Different blocks can use
different combinations because their joint loss is a maximum.

Start with residual masses \(r_j=1\) and a zero accumulator in the
block. Let \(A=\{j:r_j>0\}\), \(q=|A|\). If the load exceeds the
capacity, there are
\[
                  \sum_{j\in A} n_j> e(D+q)
\]
answers in these rows. Lift each to \((v_{ji},\mathbf e_j)\), where
\(\mathbf e_j\) is its coordinate label in \(\R^q\). The affine
dimension is at most \(D+q-1\). Intersect the convex hulls obtained
by deleting up to \(e\) indices. Any \(D+q\) of the hulls contain
a common undeleted index. Helly's theorem gives a point
\((z,\alpha)\) in all the hulls. In every representation its mass
in row \(j\) is \(\alpha_j\). Add \(\tau z\) to the accumulator and
decrease \(r_j\) by \(\tau\alpha_j\), where
\[
                    \tau=\min_{\alpha_j>0}\frac{r_j}{\alpha_j}.
\]
At least one row leaves. Keep all the observations. For any fixed
deletion set restrict it at each step to the currently used indices
and add the resulting nonnegative coefficients. The final row
masses are all one, even if a surviving index contributes several times.

At initialization repeat this procedure until \eqref{quota} holds.
The resulting sets are legal choices in the upper game.
After each query follow that game, retaining a virtual active row
of zero mass if more than one mass vanished in a block. More explicitly,
on a game overflow remove one zero-mass row if available. If all
game rows in that block have positive mass, perform the step above
and remove one of the rows just completed. Thus the game sets contain
all unfinished rows at all times. Real queries of virtual rows are
allowed. When all game sets are empty all blocks are complete.

For \(e=1\) one only needs a nonzero solution of
\[
                \sum_{ji}c_{ji}v_{ji}=0,\qquad
                \sum_i c_{ji}=0\quad(j\in A).
\]
Its positive and negative parts, divided by their common total,
give disjoint representations of a point with the required labels.
For larger \(e\), finite linear feasibility with one set of coefficients
per deletion pattern suffices.

\section{Realizing arbitrary removals}\label{sec:flags}

The property required of a block is the following. In suitable
linear coordinates its dual is \(\R^{a\times b}\), \(D=ab\),
and every nonzero rank-one matrix is a positive multiple of an
exposed dual unit vector. Throughout this section \(a,b\) are matrix
sizes within a single block. This property holds for a smooth
normed space by taking \(b=1\). Indeed every norm-one functional
attains its norm, and smoothness makes the norming functional unique.
For rectangular matrices with the operator norm, a unit rank-one
matrix exposes its own functional under the real Frobenius pairing.
For example, after unitary changes of basis the operator norm at
the matrix with sole nonzero entry \(1\) in position \((1,1)\) has
derivative \(\Re H_{11}\) in direction \(H\), by the simple largest
eigenvalue of the squared modulus. For complex matrices of size
\(a_0\times b\), stack real and imaginary parts to obtain \(a=2a_0\).
Every real rank-one array becomes a complex rank-one matrix.
The argument uses the real pairing, with the given operator norm
as loss.

In such a block the coordinate functionals and the negative of
their sum form a minimal positive family of size \(D+1\) after
normalization. In a maximum product every exposed dual functional
is supported in one block, and each exposed direction of a block
is exposed in the product. This follows from the sum norm on the
dual. Consequently \(\rankb(X)=D_*\). Under the row assumptions
Theorem~\ref{deletion} forces at least \(1+s+(D_*+1)e\) queries
per row on a fixed schedule. Repeating each selected site that many
times suffices by the same theorem. This proves \eqref{fixed}.

\subsection{Rank-one lists}
We need to increase a row's dimension after an arbitrarily chosen
different row has been removed. A single choice of directions must
work for every order of removals.

\begin{lem}\label{lists}
For each of finitely many rows there exists an ordered basis
\(L_{j1},\ldots,L_{jD}\) of rank-one matrices with two properties.
Consecutive matrices share a left or a right factor. The union
of arbitrary initial segments is independent whenever their total
length is at most \(D\).
\end{lem}
\begin{proof}
Take right vectors \(y_{jt}\in\R^b\), \(1\le t\le b\), for all rows
from a Vandermonde curve at distinct parameters. Any at most \(b\)
are independent. In row \(j\) take left vectors \(x_{j1},\ldots,x_{ja}\).
For each successive \(t\), list \(x_{ji}y_{jt}^{\,T}\) in increasing
order of \(i\) for odd \(t\) and decreasing order for even \(t\).
Consecutive terms have the required common factor.

Fix a profile of initial segments of total length at most \(D\).
There are \(c\) complete columns and at most one partial column
per row. Provided the left vectors form a basis in each row, the
complete columns span \(\R^a\) tensored with the span of their
\(c\) right vectors. In the quotient on the right, any at most
\(b-c\) remaining right vectors are independent. The partial
columns have at most \(a(b-c)\) terms in total. Place these terms
in order, keeping each partial column together, cyclically in
\(a\) coordinate positions. Within a partial column no position
repeats, and no position receives more than \(b-c\) terms. Assign
the indicated coordinate vectors as left factors, extending each
row to a basis. The partial terms are now independent in the quotient.
This gives one nonzero minor polynomial for the profile. The product
of one such polynomial for every profile, together with the left
basis determinants, is nonzero. A common choice of real left vectors
therefore works.
\end{proof}

\subsection{A table of replies}
We construct an adversary for \eqref{cuts}. On a contact in row \(j\)
its answer is \(\sigma_i V\), where \(V\) is the table entry described
below. At a noncontact or outside the rows it gives zero. Only contacts
can have nonzero coefficients. We describe one block at a time.
The unused blocks of a test are zero.

An active row of load \(k\) holds \(k+1\) reply types and as many
nonzero test functionals \(\psi_1,\ldots,\psi_{k+1}\).
A type is an index label, even when its vector coincides with another.
Each type may occur at most \(e\) times. We require
\begin{enumerate}
\item the functionals sum to zero and span the first \(k\)
      directions of Lemma~\ref{lists},
\item the last functional is a nonzero multiple of \(L_{jk}\),
      and every functional lies on an exposed ray,
\item deleting one's own type for each test gives an inconsistent
      family of inequalities \eqref{cuts}, even with all old
      replies retained in the other rows.
\end{enumerate}
Here is a quantitative version of the last requirement.
Keep the earlier entries of retired rows in the table and include
zero as a possible further entry there. For a test \(\psi_t\) of
row \(j\), put
\[
 b_{it}=\begin{cases}
   \min_{V\ {\rm of\ type}\ne t\ {\rm in\ row}\ j}\psi_t(V),&i=j,\\
   \min\bigl(\{0\}\cup\{\psi_t(V):V\ {\rm in\ row}\ i\}\bigr),&i\ne j .
 \end{cases}
\]
Use every table entry, including reserved types. With
\(M=E/\min d\) require
\begin{equation}\label{margin}
 S_j=\sum_t\sum_{i=1}^p\min\{\eta b_{it},M b_{it}\}>0 .
\end{equation}
Indeed, if a coefficient vector survives deletion of type \(t\),
its absolute mass in row \(i\) lies between \(\eta\) and \(M\).
Thus the inner sum bounds its cost from below. If none survives,
the test fails directly. Summing over \(t\) proves inconsistency.

Initially each active row holds \(L_{j1},-L_{j1}\). Use the two
replies having value \(-1\) on their own test, \(1\) on the other
and zero on other active rows' tests. They exist by independence,
and \(S_j=2\eta\). Inactive rows receive zero. Retiring a row
releases its test directions without imposing any change on past
answers. Further zeros are already included in the bounds for
other rows.

\subsection{Increasing a load}
Suppose row \(j\) is to grow from \(k\) to \(k+1\) after any
required removal. Set \(L=L_{j,k+1}\). Replace its last functional
and append a new one as follows,
\[
      \psi_{k+1}\longmapsto\psi_{k+1}+\mu L,\qquad
      \psi_{k+2}=-\mu L,\qquad \mu>0 .
\]
The sum stays zero. Both new directions lie on exposed rays by
the common factor and independence. The first \(k\) old tests,
\(L\), and bases of the other active test spaces are independent.
Choose \(B_0>0\) larger than all absolute old test values on the
old entries of row \(j\). For the new reply \(V_{\rm new}\) prescribe
\begin{equation}\label{new}
 \psi_i(V_{\rm new})=B_0\ (1\le i\le k),\qquad
 L(V_{\rm new})=(k+1)B_0/\mu ,
\end{equation}
and zero on the other active test spaces. The modified old test
then also takes value \(B_0\) there.

As \(\mu\downarrow0\), the contribution of the old tests to
\eqref{margin} tends to its previous value. The large new reply
does not lower the minima, and the old entries are fixed.
The appended test excludes precisely the new type, so its contribution
is \(O(\mu)\). Other rows' margins persist because of the zero
conditions in \eqref{new}. Choose \(\mu\) small enough. This proves
the induction including changes that occur after many previous
observations.

\subsection{From the table to the lower game}
The first \(e+1\) unmarked answers in an initially active row use
the first type \(e\) times and the second once. More generally
use consecutive types in batches of size \(e\). When the load
\(\ceil{(n_j-e)/e}\) increases, a new type is needed. If the
adversary removes this same row, give zero in that block. If it
removes another row, retire that row first, then perform the
extension above. If there is room, just extend.
Perform the operations in all blocks for the same query.
A failing test in one block ignores all other coordinates and
deletes at most \(e\) entire answers, irrespective of the type
boundaries in the other blocks.

To justify initialization for an arbitrary order of queries, fix
the adversary's initial mark distribution and active sets before
the first query. Reserve the initial replies even in rows that
have not yet been visited. Insert the prescribed initial marks
on the first visits to each row. Simulate only those further queries
that come after a row has received its \(e+1\) initial answers
and while it is active in some block. All reserved types remain
in the table if their row retires before they are issued.
Extra queries of wholly inactive rows give zero after their
reservations. This simulation may reveal less information to the
actual procedure than the counting game gives to the player.

Stopping before any row has \(e+1\) unmarked answers is impossible
by deleting every answer in that row and applying \eqref{essential}.
While any block has an active row, \eqref{margin} forbids stopping.
Thus a strategy of the adversary that violates the count constraint
at the end of the lower game also defeats any procedure for
\eqref{cuts}. Additional queries can only increase the actual counts.
Theorem~\ref{duality} proves the converse and completes the proof
of Theorem~\ref{games}.

\section{Exact ranks and total costs}\label{sec:cost}

We prove Theorems~\ref{main} and~\ref{order} under the row assumptions.
The formulas also hold for \(e=0\), with no extra unmarked queries
and a worst-case concentration of marks at the chosen rows.

\subsection{The upper bound for each rank}
In the upper game always query a row of least paid count among
the active rows, taking a fresh decision after a mark.
Suppose \(q\) rows finally have \(m_j\ge e+1+k\), with \(k\ge1\).
Assign each to a block where it was active when it first reached
this count. A row already there at initialization has at least
\(k\) marks and can be assigned arbitrarily.

For a block \(b\), let \(q_b\) be the number assigned.
Ignore the \(q_b^0\) rows already at the threshold at initialization.
Just before the first of the others reaches the threshold, all
\(q_b-q_b^0\) are still active in \(b\), since active sets only shrink.
They each have paid count at least \(e+k\). Therefore
\[
 k(q_b-q_b^0)\le
 \sum_{j\ {\rm in\ this\ set}}(n_j-e+l_j)
 \le eD_b+\sum_{j\ {\rm in\ this\ set}}l_j .
\]
The inequality also holds with an empty set. Adding the initial
rows shows that the final marks among rows assigned to this block
number at least \((kq_b-eD_b)_+\). Each row was assigned only
once. Summing proves the upper bound in \eqref{fill}.
For unmarked counts choose instead a row with least \(n_j\) and
ignore the marks in the same argument. Then \(K_q(0)\) is the
\(q\)-th largest member of \(\mathcal L(e)\), since the count
of entries at least \(k>0\) is
\(\sum_b\min(p,\lfloor eD_b/k\rfloor)\). Summation proves the
right inequality in \eqref{general}, with at most \(s\) marks added.

\subsection{A simultaneous obstruction for a chosen rank}
Let \(k=K_q(s)\). Assign \(q\) distinct rows to blocks according
to a minimizing allocation in \eqref{fill}.
For rows assigned to block \(b\) split
\(k=c_j+s_j\) into nonnegative integers with
\[
          \sum_{j\mapsto b}c_j\le eD_b,\qquad
          \sum_{j\mapsto b}s_j=(kq_b-eD_b)_+ .
\]
Spend \(s_j\) marks first in each such row. In block \(b\)
use the primal basis dual to the coordinate functionals of
Section~\ref{sec:flags}. Distribute the \(c_j\) slots over its
\(D_b\) coordinates using each coordinate at most \(e\) times
in total. After \(e\) zero vectors in row \(j\), give its sequence
of \(c_j\) basis vectors, then zero forever. Other blocks give
zero in this row. As before, multiply at contacts by their signs
and give zero at noncontacts.

If \(n_j\le e\), deleting that row suffices to defeat the test.
If \(e<n_j\le e+c_j\), use the sum of the \(D_b\) coordinate
functionals as a positive test. Deleting the first \(e\) answers
in this row gives a lower bound of \(\eta\) by \eqref{essential}.
For the negative of each individual coordinate functional, delete
all its assigned answers in all rows. This uses at most \(e\)
deletions for that test and leaves cost zero. All these functionals
are on exposed rays and sum to zero. This contradicts \eqref{cuts}.
It follows that all assigned rows require at least \(e+1+k\)
paid queries. Taking \(s=0\) proves the unmarked version as well.
The argument forces the chosen rank on one history. It makes no
claim that every rank is simultaneously forced.

\subsection{Total lower bound}
Choose nonnegative \(p_b\) summing to \(p\) so that
\[
       \sum_b\sum_{r=1}^{p_b}\fl{D_b/r}=\Top_p\mathcal L(1).
\]
This is possible by taking initial segments in each decreasing list.
Assign disjoint sets of \(p_b\) rows to the blocks.
In the lower game use any \(\min(p_b,D_b)\) of them as initial
active rows in block \(b\). Spend all \(s\) marks at initialization.
When an overflow occurs with \(r\) active rows, remove a row of
largest load. Its load is at least
\(\ceil{(D_b+1)/r}=1+\fl{D_b/r}\).
Since \(k(n)=1+\lfloor(n-e-1)/e\rfloor\), its number of additional
answers beyond \(e+1\) is at least \(e\fl{D_b/r}\).
No row is charged in two blocks. Summing over removals proves the
left inequality of \eqref{general}. The two sides agree for \(e=1\).

\subsection{Real scalar blocks for every replacement budget}
Here is a separate argument that removes all rounding losses in the
maximum norm on \(\R^B\). Begin with one real block and the weighted
answers at the selected sites. Ignore marks by repeating a query.
After \(e+1\) answers per row take \(e\) further answers. If a row
has \(n_j=e+1+c_j\) sorted answers \(a_{j,1}\le\cdots\le a_{j,n_j}\),
query a row maximizing
\[
             W_j=a_{j,e+1}-a_{j,1+c_j}.
\]
This difference is nonnegative and never increases as answers are
added. At the end we claim that
\begin{equation}\label{scalar}
 \max_{\sum u_j\le e}\sum_j a_{j,1+u_j}
          \ \le\
 \min_{\sum v_j\le e}\sum_j a_{j,n_j-v_j},
 \qquad u_j,v_j\in\mathbb Z_{\ge0}.
\end{equation}
Fix \(u,v\). A row can give a positive difference only if
\(u_j+v_j\ge n_j\), so at most one row can do so.
Its difference is at most its final \(W_j\).
In that case
\[
       \sum_{i\ne j}(u_i+v_i)\le e-1-c_j
                <\sum_{i\ne j} c_i .
\]
Some \(i\ne j\) has \(u_i+v_i<c_i\).
Just before its last additional query row \(i\) had \(e+c_i\)
answers. Trimming the two ends of its final list by \(u_i,v_i\)
leaves at least \(e+1\) of those old answers. Any such subset
has range at least the then current \(W_i\), since it contains
a value at least the \((e+1)\)-st smallest and one at most the
\((e+1)\)-st largest. At that step \(W_i\) dominated \(W_j\),
which in turn dominated the final \(W_j\). This cancels the
possible positive difference and proves \eqref{scalar}.
For every admissible actual deletion pattern, the interval in
\eqref{scalar} lies in the sum of the remaining row intervals.
Any point in it works.

Run this scalar strategy in each block, supplying its requested
answers from the same row prefixes. A new query is made only when
the requested unmarked entry is missing. Each block uses \(e\)
extra answers in total and at most \(e\) in one row. The number
of extra answers actually obtained in a row is the maximum of its
extra counts over the blocks. The sum of the maxima is at most
\(e\min(p,B)\). The lower bound of \eqref{general} agrees.

\subsection{A saving from completed rows}\label{sec:save}
The following refinement illustrates an effect lost when the upper
game discards a completed row. Take a single block of dimension \(D\).
Suppose \(p>D,\ e\ge2\) and no integer from \(2\) through \(D+1\)
divides \(eD+1\). Then
\begin{equation}\label{saving}
        N_{\ad}\le p(e+1)+s+\sum_{q=1}^p\fl{eD/q}-1 .
\end{equation}
In particular \(D=2,\ e=2,\ p=3\) has exact cost \(15+s\).

To prove this, retain the initial hull \(P_i\) of the first \(e+1\)
weighted answers at every row. Write \(w_i(u)\) for its width in
direction \(u\). Call a row dominant if
\(w_i(u)>\sum_{j\ne i}w_j(u)\) in some direction. There are at most
\(D\) dominant rows. For each take such a direction \(u_i\) and
a difference \(v_i\) attaining \(w_i(u_i)\). The matrix
\((u_i(v_j))\) on the dominant rows is strictly diagonally dominant
and has rank at most \(D\).

Use the construction of Section~\ref{sec:count} on the unfinished
rows, choosing a row of least unmarked count and giving dominant
rows priority in a tie. We claim that if the last unfinished row
\(j\) is nondominant, the procedure can finish at \((D+1)e\)
answers there. For each deletion set \(H\) of size at most \(e\),
let \(K_H\) be the sum of the hulls of all answers left in each
row. To prove intersection, consider at most \(D+1\) such sets.
If there is a common surviving index of row \(j\), use the previous
accumulator plus this answer times the remaining mass. Otherwise
the deletions partition all \((D+1)e\) indices of \(j\), leaving all
other rows intact. Two of its first \(e+1\) answers \(x,x'\) belong
to different deletion sets. For \(P=\sum_{i\ne j}P_i\), nondominance
gives \(P_j-P_j\subseteq P-P\) by the support function criterion.
Thus \(x+P\) meets \(x'+P\), and any point of intersection works
for the chosen sets. Helly's theorem proves the claim. This step
may recompute the output from the whole history.

Count simultaneous removals in any order. A row removed with \(q\)
rows left just before removal has at most \(B_q=e+1+\fl{eD/q}\)
unmarked answers. This follows by looking at its last additional
query, when at least \(q\) rows were still present. If there were
no saving, every row would attain its bound. Consider the last
nondominant row to leave, at some \(q\le D+1\).
Every remaining dominant row has count at least as large, by
the tie rule. At stages \(q\le eD\) the sum of active counts at a
removal is at most \(e(D+q)+1\). Indeed the initial counts satisfy
this bound in that range, additions stop at the threshold, and
each removal takes away at least \(e+1\) answers. At larger stages
the initial counts suffice to remove a row without adding answers.
If \(q\ge2\), then
\[
     qB_q-\bigl(e(D+q)+1\bigr)=q-1-(eD\bmod q)>0 ,
\]
a contradiction. If \(q=1\), reaching \(B_1\) requires a final
query with just this row left, since \(B_2<B_1\).
The whole-history argument saves that query.

\section{Two replacements in the plane}\label{sec:plane}

We prove the following assertion under the row assumptions. An answer
is one vector, so a single replacement can affect every block.

\begin{thm}\label{thm:planar}
Under the block assumptions of Section~\ref{sec:first}, if \(e=2\) and \(D_*\le2\) in \eqref{product}, then
\[
         N_{\ad}=3p+s+2\Top_p\mathcal L(1).
\]
In particular a single planar Euclidean output requires \(7+s\)
queries for one row and \(3p+6+s\) for \(p\ge2\).
\end{thm}

For four planar rows the bound \eqref{general} gives 18 to 20
unmarked answers. Section~\ref{sec:save} reduces the upper bound
to 19. The last saving uses the areas of two triangles. In one
branch the strategy asks the longer of two lists twice in succession.

We work in a single plane and use the weighted answers of
Section~\ref{sec:count}, denoted here by points. Keep every
answer, including those of completed rows. For \(|H|\le2\), write
\(S_H\) for the sum of the row hulls after deleting the indices in
\(H\). It suffices to find a point in every \(S_H\).

\subsection{A certificate of failure}
Use the residual masses of Section~\ref{sec:count}. Suppose that
only row \(j\) is still active. Each other row is complete.
If \(\bigcap_H S_H=\varnothing\), there are two or three sets \(H_l\)
and nonzero linear forms \(u_l\) on the plane such that
\begin{equation}\label{badplanes}
 \sum_l u_l=0,\qquad
 m_{il}=\min\{u_l(x): x\text{ survives in row }i\text{ under }H_l\},
 \qquad \sum_{i,l} m_{il}>0.
\end{equation}
Indeed each polygon \(S_H\), including a segment or point, is the
intersection of finitely many supporting half-planes. Farkas'
lemma gives a nonnegative combination with normal zero and
positive lower bound. Maximize that bound among combinations with
coefficients summing to one and use an extreme maximizer. Its
positive support has size at most three with a unique linear
relation up to scale. Absorb the coefficients in the normals.
For three normals any two are independent.

Every index of row \(j\) belongs to some \(H_l\). Otherwise the
accumulator plus the remaining mass times an undeleted point
belongs to all \(S_{H_l}\), contradicting \eqref{badplanes}.
Call \(l\) a label of an index if \(H_l\) deletes it.
There are at most six label occurrences, at most two of each label.
We will only use \eqref{badplanes} with \(n_j\ge4\). Hence at most
two occurrences lie outside \(j\), and each other row has a common
surviving point. Consequently
\[
 d=\sum_l m_{jl}>\sum_{i\ne j}r_i,\qquad
 r_i=-\sum_l m_{il}\ge0\quad(i\ne j).
\]
In this section \(r_i\) denotes a slack, independent of the
residual masses. The coordinates
\(s_{il}(x)=u_l(x)-m_{il}\) sum to \(r_i\) off row \(j\)
and to \(-d\) on row \(j\). A coordinate is nonnegative unless
the corresponding label occurs at the index in question.

\subsection{Tests on the last row}
In each of the rows under comparison designate three of the
observed points as a reference triple. Designations may be revised
as more answers arrive. Write \(P_i\) for its hull,
\(K_i=P_i-P_i\), and \(w_i(u)\) for its width. Dominance is
as in Section~\ref{sec:save}. Equivalently, \(i\) is nondominant if
\(K_i\subseteq\sum_{a\ne i}K_a\). Comparisons may omit rows other
than \(j\). We may also use extra reference points in the other
rows. Shrinking those rows preserves strict dominance of \(j\).

\begin{lem}\label{fourpts}
Suppose that \eqref{badplanes} holds.
\begin{enumerate}
\item At six points in the last row its reference triple is dominant.
\item At four points its reference triple is dominant after deleting
at most one reference point in total from the other rows.
\item At five points suppose its reference triple is nondominant.
There are three labels. After renumbering, the groups in \(j\)
have sizes \(2,2,1\) with one label per index. Exactly one
reference index \(y\) of another row has label 3.
The triple of \(j\) consists of the singleton and one full
two-point group.
\end{enumerate}
\end{lem}
\begin{proof}
The triple contains an index carrying just one label \(l\), since
there is at least one further index. Another member of the triple
lacks \(l\). The first has \(s_{jl}\le-d\), so \(w_j(u_l)\ge d\).
All other rows after removal of their labelled indices have
widths at most \(r_i\) in that direction. This proves the first
claim, and the second if at most one distinct outside index is
labelled.

Here is a way to keep one outside index \(y\), say in row \(a\),
with a single label 3. Suppose the triple contains a point with
only label 1 and one with only label 2. Take \(\alpha,\beta\ge0\),
not both zero, such that
\[
           \alpha s_{a1}(y)=\beta s_{a2}(y).
\]
Here and below we also write \(y\) for the point at that index.
Both slacks are nonnegative. Along
\(u=\alpha u_1-\beta u_2\) the width of the triple is at least
\((\alpha+\beta)d\). Off row \(j\) the expression
\(\alpha s_{i1}-\beta s_{i2}\) on unlabelled points belongs to
\([-\beta r_i,\alpha r_i]\), and at \(y\) it is zero.
Thus we can retain \(y\) and still have dominance.

With four points in \(j\) and two distinct outside indices
labelled, all six places are used. In row \(j\) the group sizes
are \(2,2,0\) or \(2,1,1\). In the former case retain one of the
two outside indices of the missing label. In the latter case the
triple includes a member of the double group and a singleton.
Retain the outside index of the other singleton's label.
This proves the second claim.

For five points and a nondominant triple there must be an outside
labelled reference point. All six places are then used and the
sizes are \(2,2,1\). The preceding argument shows that the
triple cannot meet both double groups.
\end{proof}

In each row \(i\) with at least four observations, designate four
indexed points including the reference triple. Define
\[
        A_i=\max_{x,y,z}|\det(y-x,z-x)|,
\]
where the maximum runs over triples of these four points, in the
same coordinates for every row. Fix both sets of four indices
before the next query and keep them fixed for the area comparison.
All observations, including subsequent ones, remain available
in the convex hulls defining \(S_H\).

\begin{lem}[Area comparison]\label{area}
Suppose the last active row \(j\) has five points and another
row \(k\) has at least four. If both reference triples are
nondominant and \(A_k\ge A_j\), then \(\bigcap_H S_H\ne\varnothing\).
\end{lem}
\begin{proof}
Use just the reference triples in the dominance comparisons.
If the intersection is empty, Lemma~\ref{fourpts} gives three
groups. The four chosen points of \(j\) meet all three.
Let \(T\) be the triangle in the original plane whose vertices
have slack vectors \((s_{jl})_l=-d\,\mathbf e_b\), \(1\le b\le3\).
Write \(K=T-T\). Any triangle formed with one point of \(j\)
from each group contains \(T\). All have the same orientation
in group order. In fact the three slack vectors divided by \(-d\)
form a matrix with row sums one and nonpositive off-diagonal
entries. It is strictly diagonally dominant, with positive
determinant by the segment to the identity. Its inverse is
nonnegative by applying the minimum-component test to a system
with nonnegative right side. This proves both assertions.
On deleting the exceptional point \(y\) in the other rows,
all remaining differences in row \(i\ne j\) belong to
\((r_i/d)K\), by the nonnegative slack coordinates of sum \(r_i\).
If \(r_i=0\) all those differences vanish.

We have
\begin{equation}\label{areas}
 \max_{b,c\in K}|\det(b,c)|\le A_j,\qquad
 \max_{b\in K_j,\ c\in K}|\det(b,c)|\le A_j .
\end{equation}
For the first bound, enlarge \(T\) to a triangle from the four
points and test edge vectors. For the second it suffices to take
a difference \(b\) from the reference triple. For points of
different groups use a triangle containing both. For points in
the same group use a triangle with one of them and the two
other groups. Test \(c\) on its edges. An edge sharing a point
with \(b\) gives the asserted bound directly. For the opposite
edge the two points lie on the same side of its line by the
orientation assertion. The difference of their signed double
areas has absolute value at most \(A_j\).

Put \(t=r_k/d<1\). In estimating \(A_k\) take triangles only
from its four designated indices. The failure certificate uses
the full history. If \(y\) lies outside row \(k\), every designated
edge is in \(tK\), so \(A_k\le t^2 A_j<A_j\) by \eqref{areas}.
Otherwise Lemma~\ref{fourpts} places the unique outside label
on a reference index \(y\) of \(k\), irrespective of any further
observations. Every designated triangle contains at least two
reference indices. Take an edge \(b\) in the triple, with \(y\) as
one endpoint when present, and another edge \(c\) avoiding \(y\).
Then
\[
 c\in tK,\qquad
 b\in K_j+\sum_{i\ne j,k}K_i
      \subseteq K_j+\left(\sum_{i\ne j,k} r_i/d\right)K ,
\]
where the middle inclusion uses nondominance of \(k\).
It follows that \(A_k\le t(2-t)A_j<A_j\).
Here \(A_j>0\) since a triangle on its four points contains \(T\).
Both cases are contradictions.
\end{proof}

\begin{ex}\label{reversal}
The area order matters. Write \(o=(0,0)\), \(v=(0,3)\),
\(w=(10,0)\), \(z=(1,0)\). Consider the four lists
\[
 (o,o,v,w,w),\quad(o,o,v,o),\quad(o,o,o,o,z),\quad(o,o,o,o).
\]
The first triples are all nondominant. The first and third rows
have areas \(A_1=30\), \(A_3=0\) on four points. With the displayed
fifth answers the intersection is empty. Delete the first two
zeros of row 1, the two copies of \(w\), or the two copies of
\(v\), respectively. The forms \((3,10),(-3,0),(0,-10)\)
sum to zero and have minima \(30,-3,0\) on the three sums.
The last three rows could already have been completed, since
each has three zeros. Using the last query for a sixth answer
in row 1 instead of \(z\) works for every such answer.
\end{ex}

\subsection{Six extra queries}
\begin{proof}[Proof of Theorem~\ref{thm:planar}]
The lower bound is \eqref{general}. Ignore marks by repeating a
query. For one or two rows the upper bound follows from
\eqref{general}, and for three from \eqref{saving}.
In these cases the strategies use at most seven answers per row.

Start with three answers in each of \(p\ge4\) rows. Use the
lifted construction of Section~\ref{sec:count} until four rows
are active. Indeed \(3q>2(q+2)\) for \(q>4\). Count only one
retirement at a time, retaining virtual rows as needed. We use
only these four rows in the width comparisons. At four, three
and two active rows a retirement is possible as soon as their
total counts are 13, 11 and 9 respectively. At one row we can
always finish at seven. The preceding tests permit earlier
termination by using the whole history.

Start with the initial reference triples. Give priority to
dominant rows, of which there are at most two. Ask a first row
\(A\) and retire one row. We describe all possible retirements.
A pair of counts below refers to active rows only.

\smallskip\noindent
\emph{\(A\) stays active.}
The counts are \(4,3,3\). Ask one of the three-point rows with
priority as above and retire a row. If \(4,4\) remain, ask either,
retire one, and finish with at most three more queries.
If \(4,3\) remain, the three-point row is nondominant.
Ask both rows once, retire one, and finish at seven points in the
first or six in the second by Lemma~\ref{fourpts}. Each route costs
at most six extra queries from initialization.

\smallskip\noindent
\emph{\(A\) retires.}
Call the three other rows \(B,C,D\), with \(B\) dominant if one
is. Ask \(B\) to reach \(4,3,3\). We will choose between \(C,D\)
and call the next row queried \(C\), so the counts become \(4,4,3\).
If \(D\) retires, ask \(B\) once more and retire a row. Finish
at seven if \(B\) remains or at six if \(C\) remains, using the
initial nondominance of \(C\). This costs at most six extra
queries. For the other retirements we specify the choice of \(C\).

\smallskip\noindent
\emph{First rule.}
If \(B\) was initially nondominant, keep the initial designations
and take either choice. Otherwise, if some triple of its four points is nondominant against the
other initial triples, designate such a triple. At most one
of \(C,D\) is then dominant. Indeed if both were, dropping
\(B\) would leave three dominant rows, including \(A\) which
was initially dominant in this case. Choose the dominant one
of \(C,D\), if present, to be \(C\). When \(B\) retires,
\(C,D\) are nondominant with the initial designations. When
\(C\) retires, \(B,D\) are nondominant with the chosen designations.
In either case bring \(D\) to four. Four of the six extra queries
have been used. Ask the row of larger \(A_i\) first, breaking
ties arbitrarily. Retire a row and use at most one more query.
If the queried row stays, finish at six by Lemma~\ref{fourpts}.
If it retires, call it \(k\) and retain all five observations.
Use the four indices fixed before the query to compute \(A_k\).
The other row \(j\) then receives its fifth answer. Since the
area order \(A_k\ge A_j\) on the designated points is unchanged,
Lemma~\ref{area} finishes the construction.

\smallskip\noindent
\emph{Second rule.}
It remains that \(A,B\) were initially dominant and every triple
of \(B\)'s four points is dominant against the other initial
triples. Compare the three initial points of \(A,C,D\) with all
four points of \(B\). At most one of \(C,D\) can become dominant
by removing at most one point in another row.

To prove this, a removal outside \(A,B\), or no removal, cannot
work. Keeping just the initial triple of \(B\) would then give
three dominant rows. If both can become dominant by removing
points of the same row, omit that row entirely. Together with
the remaining initially dominant row, restricted to its initial
triple, this again gives three. Finally, if the two removals are
in different rows, omit \(A\) and remove the indicated point of
\(B\). Both \(C,D\) would be dominant and the remaining triple
of \(B\) would be dominant as well. Each conclusion contradicts
the planar bound.

Call that row \(C\) if it exists. Otherwise use either order. After asking \(C\), if \(B\) or \(C\) retires, the counts
are \(4,3\) with \(D\) the shorter list. Ask the longer list
twice. At \(6,3\) retire a row. One query remains. It brings the
longer list to seven if still active. If \(D\) is left, four points
suffice by the second part of Lemma~\ref{fourpts}, since
\(D\) could not become dominant in the indicated comparison.
This completes the single-block strategy.

Run all blocks using the same row prefixes as in the scalar case.
In a planar block at most four extra queries occur in one row
and at most six in total. In a scalar block at most two occur
in total. Assign each row to a block attaining the largest
extra count there. A planar block assigned \(a\) rows accounts
for at most \(\min(4a,6)\), a scalar block for at most
\(\min(2a,2)\). Their sum is at most the sum of the \(p\) largest
entries taken together from \((4,2,0,\ldots)\) for each plane
and \((2,0,\ldots)\) for each line. This is \(2\Top_p\mathcal L(1)\).
At most \(s\) actual marks are charged across all blocks.
\end{proof}

\section{Unequal prices and joint constraints}\label{sec:weighted}

With one replacement, denote the extra counts beyond two by \(c_j\).
A live row has load \(1+c_j\). Even for one block the price of a
query can change the best order. For two rows in dimension two with
prices \(w\ge v>0\) and no marks, querying the expensive row first
after initialization costs in the worst case
\(\max(2w,w+2v)\) extra. Querying the other first gives
\(\max(2v,v+2w)\). These costs follow by letting the adversary choose
which row survives the first overflow.

\subsection{An explicit five-row calculation}
Take one block of dimension \(14\), prices \(2,2,3,3,4\) and no
marks. The first two answers in each row cost \(28\).
Afterwards, every time the live loads sum to \(15\) the adversary
removes one row. Charge the final extras of that row at removal.
The other rows retain their extras. The minimum worst-case total
price is \(118\).

To check the lower bound, allow the extras of surviving rows to be
reset to zero free of charge after each removal, with the earlier
charges on those rows waived. Equivalently, solve the post-removal
problem with zero lower bounds on surviving extras.
For a multiset \(S\) of prices the resulting lower bound satisfies
\(R(\varnothing)=0\) and
\begin{equation}\label{relax}
 R(S)=\min\left\{t\ge\max_j R(S-j):
     \sum_{j\in S}\fl{\frac{t-R(S-j)}{w_j}}\ge15-|S|\right\}.
\end{equation}
Here \(S-j\) removes the indicated copy of \(w_j\). Indeed, the
terms in the sum are the allowed extra counts before the next
removal for a proposed price \(t\). In the real game inherited
counts can only restrict these choices.

\begin{table}[ht]
\centering\small
\caption{A strategy at every overflow. The string lists the prices
of the live rows. The tuple gives the cumulative extra counts in
that order. The last two columns give the relaxed lower bound and
the price guaranteed by the displayed strategy.}\label{certtable}
\begin{tabular}{@{}lcrr@{\quad\quad}lcrr@{}}
\toprule
\(S\)&\(c\)&\(R\)&\(U\)&\(S\)&\(c\)&\(R\)&\(U\)\\
\midrule
2  &\((14)\)&28&28 &223 &\((2,4,6)\)&60&60\\
3  &\((14)\)&42&42 &224 &\((2,3,7)\)&70&70\\
4  &\((14)\)&56&56 &233 &\((2,5,5)\)&67&67\\
22 &\((6,7)\)&42&42 &234 &\((2,4,6)\)&78&78\\
23 &\((5,8)\)&52&52 &334 &\((3,4,5)\)&86&86\\
24 &\((4,9)\)&64&64 &2233&\((1,2,4,4)\)&72&72\\
33 &\((6,7)\)&63&63 &2234&\((1,1,4,5)\)&82&82\\
34 &\((5,8)\)&74&74 &2334&\((1,2,3,5)\)&87&88\\
   &&&&22334&\((1,1,2,2,4)\)&89&90\\
\bottomrule
\end{tabular}
\end{table}

The recursion gives \(R(22334)=89\). A price at most \(89\) would
force the first five extra counts to be at most \((1,1,2,2,4)\)
by the child values \(87,87,82,82,72\). They sum to ten, so all
must be attained. The adversary can now remove both price-two rows
at the next two removals. This costs at least \(4\), leaving
\(R(334)=86\). Hence \(90\) is necessary.

For the upper bound, at each stage increase the counts to
Table~\ref{certtable}, sorting tied prices by current extra count.
Deleting any one entry of the tuple leaves counts no larger than
the next indicated tuple. The last column for either half of the
table satisfies \(U(S)=\max_j(w_j c_j+U(S-j))\), \(U(\varnothing)=0\).
This gives \(90\) and proves the claim. The 45 transitions also give
a short independent check of the table.

\subsection{Marks and two simultaneous budgets}
In dimension eight, with two rows, one replacement and four marks,
the separate optimal second-largest counts are six unmarked and
eight paid. They cannot both be guaranteed. To see this, start the
lower game with both rows active. Until the
first overflow the two unmarked counts sum to at most ten, and at
the overflow they sum to eleven. The adversary can retain either
row until it has ten unmarked answers. Consequently, at the first
overflow both rows must individually satisfy both proposed caps.
Give all four marks initially to row one. Its unmarked count can
then be at most four, while row two can have at most six. The sum
cannot reach eleven.

Either pair of caps \((A,B)=(7,8)\) or \((6,9)\) can be guaranteed.
If both rows start active, query any row still strictly below both
caps until overflow.
Such a row exists because
\[
        \min(A,B-l_1)+\min(A,B-l_2)\ge11
        \qquad(l_1+l_2\le4).
\]
After removal the retired row satisfies both caps. A row inactive
from the start also satisfies them. This proves
the assertion even though the two second-largest counts need
not come from the same row.

\section{Extrapolation on a real diameter}\label{sec:analytic}

Let \(K\) be a nonempty compact subset of \((-1,1)\),
\(\max K<y<1\), and \(d:K\to(0,\infty)\) continuous with
\(\min d<1\). The unknown is a holomorphic
function \(F\) on the unit disk \(\D\) with \(\sup_{\D}\|F\|\le1\).
The target is \(F(y)\). Take complex blocks with the maximum norm
and ordinary errors bounded by \(d(x)\) at each query. Real scalar
blocks may instead use real-symmetric Schur functions, namely
\(g(\overline z)=\overline{g(z)}\) and \(|g|\le1\) on \(\D\).
Let \(\Scl\) be the class of pairs \((g|_K,g(y))\) obtained from
these scalar functions. Denote by \(E\) the value in \eqref{zero}.
Both vector conditions of Section~\ref{sec:dual} hold. For a complex
block, a real unit functional is the real part of a complex linear
functional of the same norm. Symmetrizing the resulting scalar
function realizes this real part on the diameter. For a maximum
product, combine block projections using the dual sum norm.

\begin{thm}\label{analytic}
There is a real finite Blaschke product \(f\) of degree \(p\ge1\),
with \(f(1)=1\), and points \(s_1<\cdots<s_p\) of \(K\) such that
\begin{equation}\label{altpoints}
         |f|\le d\ \text{on }K,\qquad
         f(s_j)=(-1)^{p-j}d(s_j).
\end{equation}
All its zeros are real and simple, one in \((-1,s_1)\) and one
in each successive gap. The same product and sites give the
ordinary optimum \(E=f(y)\) for every \(\max K<y<1\).
The \(p\) sites are minimal. There are \(p\) disjoint neighborhoods,
one per site, satisfying the row assumptions, so
Theorems~\ref{main}, \ref{order}, \ref{games} and~\ref{thm:planar} apply
under their respective block hypotheses.
The row counts include every query in the corresponding
neighborhood, even if the exact points vary.
\end{thm}

\subsection{The scalar contact pattern}
We give the proof to include positive variable noise, redundant
contacts and compact site sets. The scalar maximum exists by
normal families, lies above or at \(\min d>0\), and is below one
by the maximum modulus principle.

First take \(K\) finite. At a real-symmetric maximizer, the
Nevanlinna--Pick matrix for \(K\cup\{y\}\) is singular.
Otherwise the value at \(y\) could be increased slightly, and
symmetrization would preserve the prescribed real values.
The singular case of the finite interpolation theorem
\cite[p.~227]{am} gives a real finite Blaschke product \(f\) of degree
\(q\le |K|\). It is nonconstant. Write
\[
       f=\sigma P/P^\#,\qquad P^\#(z)=z^qP(1/z),\qquad
       \sigma=\pm1 ,
\]
where \(P\) is real and monic with all roots in the disk.
Perturb \(P\) by \(\eps Q\), with real \(\deg Q<q\) and reversal
of the perturbed polynomial still taken at degree \(q\).
The possible first derivatives on the diameter are exactly
\begin{equation}\label{tangent}
 h(x)L(u(x)),\qquad
 h(x)=\frac{(1-x^2)(1+x^2)^{q-1}}{P^\#(x)^2},\qquad
 u(x)=\frac{x}{1+x^2},\qquad \deg L<q .
\end{equation}
Indeed the numerator \(\sigma(QP^\#-PQ^\#)\) is anti-reciprocal
of formal degree \(2q\). Division by \(1-x^2\) gives a reciprocal
polynomial of formal degree \(2q-2\), with basis
\(x^i(1+x^2)^{q-1-i}\), \(0\le i<q\). The map is injective
because \(P,P^\#\) are coprime. This proves \eqref{tangent}
by dimension.

Here \(h>0\) and \(u\) is strictly increasing. Consider in order
the desired signs \(-\sgn f\) at all contacts, then \(+\) at \(y\).
If they change fewer than \(q\) times, a polynomial \(L\) with
one simple root in each change gap gives the desired strict signs.
Small positive perturbations keep all roots in the disk, move the
contacts inward and raise the target, a contradiction. Hence one
can choose \(q\) alternating contacts ending with positive sign.
This argument works for compact \(K\) whenever the maximizing
product is finite. There are only finitely many sign groups,
separated by gaps since the zeros avoid the compact contact set.
The strict inward derivative holds uniformly on a neighborhood
of the contacts, and its complement has uniform slack.

To determine the end sign, suppose \(\sigma=-1\). Then \(f(y)>0\)
and \(f(1)=-1\), so \(f\) has a real zero \(a\in(y,1)\).
Remove the factor \(B_a(x)=(a-x)/(1-ax)\) and multiply the
remaining product by a constant \(c\) with
\[
             B_a(y)<c<B_a(\max K)<1 .
\]
The new Schur function has smaller modulus on \(K\) wherever
\(f\ne0\), and a larger value at \(y\). Thus \(\sigma=1\).
Since \(f(-1)=(-1)^q\), the indicated gaps contain all \(q\)
roots, counted once apiece.

For arbitrary compact \(K\), take increasing finite subsets with
dense union, including a site with \(d<1\). The degrees of the
finite maximizers are bounded. Indeed, at least \(q-1\) of their
zeros lie in \([\min K,\max K]\), and
\[
       \min d\le f(y)\le \rho^{q-1},\qquad
       \rho=\max_{\min K\le a\le\max K}
                       \frac{y-a}{1-ay}<1 .
\]
A subsequence of the products converges on compact subsets of
\(\D\) to a finite Blaschke product, allowing factors tending
to constants if a root reaches the boundary. The limit satisfies
the constraints on the dense union and hence on \(K\), and
attains the full maximum. It cannot be constant. Apply the
compact sign argument above at its actual degree, now denoted by \(p\).

\subsection{Ordinary recovery and the necessary rows}
For any \(y>\max K\) in the diameter the product is positive at \(y\).
If a scalar competitor on just the \(p\) chosen sites had a larger
value, shrink it slightly to a function \(g\) with
\(\sup_{\D}|g|<1\) and \(g(y)>f(y)\).
The signs of \(f-g\) alternate strictly at the \(p\) sites, are
negative at \(y\) and positive close to one. There would be at
least \(p+1\) distinct real zeros in the disk. On a sufficiently
large concentric circle \(|f|>|g|\), contradicting Rouch\'e's
theorem. The same argument applies to any proposed product
satisfying \eqref{altpoints} and the stated root conditions.

For these \(p\) sites the coefficient set \eqref{coeff} is nonempty.
Indeed the pairs consisting of the ordinary scalar data and target
form a compact convex set. Extend the set downward in the target
coordinate to obtain a closed convex body. There is a supporting hyperplane at \((0,E)\).
Its target coefficient is strictly positive since the projection onto
the data coordinates contains a neighborhood of zero and the body
extends downward. Normalizing yields \eqref{coeff}.
For such a coefficient vector the functional
\(g(y)-\sum_j\ell_j g(s_j)\) is maximized by \(f\).
Its derivative vanishes in every direction \eqref{tangent}.
Polynomial interpolation therefore gives the explicit formula
\begin{equation}\label{interpolation}
       \ell_j=\frac{h(y)}{h(s_j)}
              \prod_{i\ne j}\frac{u(y)-u(s_i)}{u(s_j)-u(s_i)} .
\end{equation}

The successive sign groups of contacts number \(p\) or \(p+1\).
There are at least \(p\) by the alternation argument, and each
change uses a zero. The last group has positive sign because
all zeros are left of the last selected point. Choose a site
from each of the last \(p\) groups, taking them in
increasing order. The root
locations remain as stated by the same sign count.
Surround these groups by disjoint relative neighborhoods with
boundaries away from all contacts. Removing any one neighborhood
strictly increases the scalar optimum. Otherwise \(f\) would
remain a maximizing product on the compact complement, where
the derivative argument would require \(p\) alternating contacts
ending positively. If there were \(p+1\) groups originally,
removing an interior group joins two equal signs, and removing
the last leaves a negative final sign. Neither allows the required
sequence. With \(p\) original groups the count alone suffices.

For each removed neighborhood take a feasible scalar \(g_j\) on
its complement with \(g_j(y)>E\). For any \(a\in\A(I)\), evaluating
\eqref{coeff} at \(g_j\) gives
\[
       g_j(y)-E
          \le\sum_i |a_i|(|g_j(x_i)|-d(x_i))
          \le\sum_{i:\ x_i\ {\rm in\ row}\ j}|a_i|.
\]
This proves \eqref{essential} with a common positive \(\eta\).
Use compact copies at cuts as in Section~\ref{sec:count}.
One point per row is necessary already on the all-zero history,
since omitting one permits the opposite inputs \(\pm g_j v\).
This completes the proof of Theorem~\ref{analytic}.

\begin{ex}\label{diameter}
On \(K=[-1/2,1/2]\), let
\[
 d(x)=\frac19+\frac{8x^2}{63},\quad
 f(z)=\frac{9z^2-1}{9-z^2},\qquad y=\frac34 .
\]
Writing \(t=x^2\), the two numerators of \(d-f\) and \(d+f\)
over \(63(9-t)\) are \(2(t+63)(1-4t)\) and \(8t(79-t)\).
There are three contacts. Take \(0,1/2\) for the last two groups.
Then \(E=13/27\) and \((\ell_1,\ell_2)=(-7/45,686/729)\).
For an independent check let \(x=(0,1/2,3/4)\),
\(K_{ij}=(1-x_ix_j)^{-1}\), \(B=\diag(f(x_i))\).
The vector \(c=(8/15,-14/9,1)^T\) satisfies
\((K-BKB)c=0\). The supporting normal \(\diag(c)KBc\),
normalized to last coordinate one, is
\((7/45,-686/729,1)^T\). This follows also by differentiating
the nonnegative Pick quadratic form along a segment of Schur data.
For two complex entries in the Euclidean norm the dimension is four.
One replacement with no marks costs ten adaptive queries and
twelve on a fixed list. The redundant negative-site contact remains
available to either procedure.
\end{ex}

\subsection{When extrapolation and summation have identical costs}

\begin{prop}\label{same}
Suppose the contact set in Theorem~\ref{analytic} consists of
exactly the \(p\) selected sites. For every \(e,s\) and every
allowed output norm, the attainable count constraints of
Theorem~\ref{games} are then the same as for summation in that norm.
This assertion does not require the rank-one hypothesis. The same
conclusion holds in the presence of further contacts if all ordinary
optimal coefficient vectors on finite lists vanish there.
\end{prop}
\begin{proof}
On every list supporting an optimal coefficient vector, sum its
coefficients over the occurrences of each \(s_j\). The resulting
\(p\) coefficients again satisfy \eqref{coeff}, so
\eqref{interpolation} makes them exactly \(\ell_j\).
All coefficients on copies of a given site have the same sign.
Conversely any nonnegative splitting of each \(\ell_j\) in these
proportions preserves \eqref{coeff}. Thus, for every deletion and
test, the lower bound in \eqref{cuts} is
\[
           \sum_{j=1}^p\min_{i:\ x_i=s_j,\ i\notin H}
                              \phi(\ell_j V_i)
\]
if every site survives, and infinity otherwise.
Observations away from the selected sites are irrelevant to this
test. They can be simulated by zero in the unrestricted game, using
no marks and no budget. Removing these queries only decreases the
counts. The remaining replies \(\ell_j V_i\) are arbitrary vectors
because every \(\ell_j\ne0\). This is exactly the summation game.
Apply Theorem~\ref{duality} in both directions.
\end{proof}

In particular, for summation the attainable constraints depend on
the exposed dual rays up to linear isomorphism, independently of
the positive error radii. More generally, after identifying the
primal spaces, enlarging the set of exposed dual rays can only
increase the required budgets. Both statements follow directly
from \eqref{cuts}. For a smooth norm, all rays occur.

\subsection{Extrapolating from the even integers to the next odd integer}
At the four sites $2,4,6,8$ the error bounds below allow recovery
of $F(9)$ to within $1/70$. With two arbitrary replacements the
costs are precisely 28 and 18, as in the opening example.

\begin{cor}\label{integer}
Let $F$ be holomorphic on $\mathbb H=\{z\in\C:\Re z>0\}$ with $|F|\le1$.
Fix an integer $p\ge2$. For $z\in\mathbb H$, set
\[
 B_p(z)=\prod_{j=1}^{p}\frac{z-(2j-1)}{z+(2j-1)},\qquad
 C_p(z)=\prod_{j=1}^{p}\frac{z-2j}{z+2j}.
\]
Allow queries anywhere on $[2,2p]$ with ordinary error bound
$d_p(x)=\sqrt{B_p(x)^2+C_p(x)^2}$ and set $y=2p+1$.
The two products have no common zero, so $d_p$ is positive and continuous.
At $x_j=2j$, $d_p(x_j)=|B_p(x_j)|<1$.
For $p=4$, the four bounds are $1/63$, $1/385$, $5/3003$ and $7/1287$.

The ordinary minimax error for predicting $F(y)$ is
\[
 E_p=B_p(2p+1)=\prod_{j=1}^p\frac{p+1-j}{p+j}
     =\frac{(p!)^2}{(2p)!}=\binom{2p}{p}^{-1}.
\]
For up to two unmarked replacements in the entire experiment and no
marked erasures, the least worst-case costs to attain $E_p$ are
\[
 \boxed{\quad N_{\rm fixed}=7p,\qquad N_{\rm adaptive}=3p+6.\quad}
\]
\end{cor}
\begin{proof}
Under the Cayley map $\tau(z)=(z-1)/(z+1)$ each factor
$(z-a)/(z+a)$ becomes $(w-\tau(a))/(1-\tau(a)w)$, with $w=\tau(z)$.
Thus $B_p$ gives a real Blaschke product of degree $p$, normalized to one
at the boundary point $w=1$. Its first zero precedes the first contact,
and the rest interlace the contacts. Equality $|B_p(x)|=d_p(x)$ holds
exactly at $2,4,\ldots,2p$, with signs $(-1)^{p-j}$.

At $y$ the factors are $(p+1-j)/(p+j)$. Multiplying gives the
reciprocal central binomial coefficient in the statement.

We give an explicit certificate for ordinary measurements.
Write $x_i=2i$ for $1\le i\le p$ and $x_{p+1}=y=2p+1$. Define
\[
 P(z)=\prod_{j=1}^p(z-(2j-1)),\quad
 Q(z)=\prod_{j=1}^p(z+(2j-1)),\quad W(z)=\prod_{i=1}^{p+1}(z-x_i).
\]
Put $b_i=P(x_i)/Q(x_i)$, $c_i=Q(x_i)/W'(x_i)$ and $K_{ij}=1/(x_i+x_j)$.

The residues of $P/W$ and $Q/W$ at $x_j$ are $b_jc_j$ and $c_j$.
The partial fraction expansions of $P/W$ and $Q/W$, evaluated at
$-x_i$, give
\[
 g_i=\sum_j K_{ij}b_j c_j=\frac{Q(x_i)}{\prod_j(x_i+x_j)}>0,
 \qquad
 \sum_j K_{ij}c_j=b_i g_i .
\]
In particular $c$ annihilates the Pick matrix
$K-\diag(b)K\diag(b)$. For any allowable $F$, set $v_i=F(x_i)$.
Positivity of its half-plane Pick matrix tested on the real vector $c$ gives
\[
 \left\|\diag(c)v\right\|_K^2\le c^*Kc=
 \left\|\diag(c)b\right\|_K^2,\qquad \|u\|_K^2=u^*Ku .
\]
Here $K$ is the Gram matrix of the linearly independent functions $\exp(-x_i t)$ in $L^2(0,\infty)$. Expanding at $b$
and dropping the nonnegative quadratic remainder yields
$\Re\sum_i w_i(v_i-b_i)\le0$ with $w_i=c_i g_i$.
Rotation of $F$ by any unimodular scalar gives
\[
 \left|\sum_i w_i v_i\right|\le \sum_i w_i b_i.
\]

Since $x_1<\cdots<x_{p+1}$, the sign of $w_i$ is $(-1)^{p+1-i}$.
Hence $w_{p+1}>0$ and $\ell_i=-w_i/w_{p+1}$ has the sign of $b_i$
for $1\le i\le p$. For ordinary answers $Y_i$ at the even integers,
\[
 \left|F(y)-\sum_{i=1}^p\ell_i Y_i\right|
 \le b_{p+1}-\sum_{i=1}^p\ell_i b_i+
                  \sum_{i=1}^p|\ell_i|d_p(x_i)=b_{p+1}.
\]
Conversely, both $B_p$ and $-B_p$ admit the all-zero transcript at
every point of $[2,2p]$. Their target values differ by $2b_{p+1}$.
This proves optimality even with unrestricted ordinary sampling.

Indeed $w_i=Q(x_i)^2/(2x_i\prod_{j\ne i}(x_i^2-x_j^2))$, so the
same weights have the interpolation formula
\[
 \ell_i=\frac{h(y)}{h(x_i)}
 \prod_{\substack{1\le j\le p\\j\ne i}}
 \frac{y^2-x_j^2}{x_i^2-x_j^2},\qquad h(x)=\frac{x}{Q(x)^2}.
\]

Thus $B_p$ attains the ordinary optimum in the disk coordinates
of Theorem~\ref{analytic}. Its contact set consists of exactly the
$p$ even sites in the original coordinates. Proposition~\ref{same}
transfers the query constraints to summation over $p$ rows,
including the lower bound for algorithms that may query between
the integers. A complex scalar has real Euclidean dimension two.
Theorems~\ref{main} and~\ref{thm:planar} give the two costs.
\end{proof}

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & Target & Ordinary error & Fixed, two faults & Adaptive, two faults\\
\midrule
2 & 5 & $1/6$ & 14 & 12\\
4 & 9 & $1/70$ & 28 & 18\\
10 & 21 & $1/184756$ & 70 & 36\\
\bottomrule
\end{tabular}
\end{center}

\subsection{An exact decision procedure}
For fixed data this model also admits a decision procedure beyond
the closed cost formulas. Suppose \(K,d,y\) and the unit ball of
the output norm have semialgebraic descriptions over real algebraic
numbers. Then the minimum worst-case query count is computable for
arbitrary \(e,s\). The same conclusion holds for vector summation
with a semialgebraic unit ball and algebraic noise bounds.

Indeed, \eqref{altpoints} and the root locations give a finite
real-algebraic test at each degree. Search in increasing degree,
using universal quantification over \(K\) and clearing the positive
denominators. Theorem~\ref{analytic} proves termination and determines
\(E\). At any finite list, the possible real scalar values at the
observed points and \(y\) are exactly those satisfying the finite
Pick matrix condition, with equal values at repeated points.
Thus \eqref{coeff} and the exposed directions are first-order
conditions over the reals. Backward induction in \eqref{cuts}
uses existential choices of a site, universal quantification over
replies, and finitely many mark and stopping alternatives.
Real quantifier elimination~\cite{bpr} decides each finite horizon.
A fixed list with each selected ordinary site repeated
\(1+s+(\dim_{\R} X+1)e\) times bounds the search.
In summation the scalar coefficient constraints are already linear.
This procedure gives no practical running-time estimate.

\section{Scope and verification}

The cost is the number or assigned price of queries. The upper
game for several replacements can require many convex feasibility
constraints. For a single replacement, each block uses linear
dependence and comparisons. Neither the discrete game nor the
compact-site argument gives a bound on bit complexity.
When the two sums in \eqref{general} differ, the general total
cost remains to be determined beyond the cases settled here.
For instance, for three Euclidean rows in dimension three with
two replacements and no marks, \eqref{general} gives 19 to 20.

The accompanying code checks Table~\ref{certtable} and recomputes
its value by two separate recursions. It also checks finite instances
of the rank and total formulas, rank-one lists, extensions with
earlier replies retained, common representations after each possible
single deletion, and the two calculations in Example~\ref{diameter}.
For two replacements it enumerates the planar deletion patterns
and replays the decision rules using rational half-plane
intersections. Direct Minkowski sums verify the results after
every indexed pair of deletions in those examples.
For Corollary~\ref{integer}, exact rational arithmetic compares both
weight formulas and checks the error identity for \(2\le p\le50\).
The divisor counts are checked for \(1\le p,D\le1000\).
The file \texttt{anc/README.txt} describes all thirteen programs
and their reference logs.
The proofs do not require the computations.

\section*{Contributions and AI assistance}
Rui Hao directed the research on adaptive recovery from corrupted vector observations and its application to analytic extrapolation.

ChatGPT and Codex assisted with the proofs, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}